\documentclass[11pt,letterpaper,leqno]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\definecolor{rust}{RGB}{155,53,24}
\usepackage[pdfstartview=FitH,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\EP}{\mathrm{EP}}
\newcommand{\Pos}{\mathcal P}
\title[The collapse of all irrational numbers]{The Collapse of All Irrational Numbers\\in von Kutschera's Reconstruction of Frege}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026\qquad \href{https://doi.org/10.5281/zenodo.25772668}{doi:10.5281/zenodo.25772668}}
\edef\fregeproofarchive{\detokenize{The Collapse of All Irrational Numbers in von Kutschera's Reconstruction of Frege.zip}}
\IfFileExists{\fregeproofarchive}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\fregeproofarchive} >>} file {\fregeproofarchive}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F <FEFF00540068006500200043006f006c006c00610070007300650020006f006600200041006c006c0020004900720072006100740069006f006e0061006c0020004e0075006d006200650072007300200069006e00200076006f006e0020004b00750074007300630068006500720061002700730020005200650063006f006e0073007400720075006300740069006f006e0020006f0066002000460072006500670065002e007a00690070> /UF <FEFF00540068006500200043006f006c006c00610070007300650020006f006600200041006c006c0020004900720072006100740069006f006e0061006c0020004e0075006d006200650072007300200069006e00200076006f006e0020004b00750074007300630068006500720061002700730020005200650063006f006e0073007400720075006300740069006f006e0020006f0066002000460072006500670065002e007a00690070> /Desc (Lean sources and verification log) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [<FEFF00540068006500200043006f006c006c00610070007300650020006f006600200041006c006c0020004900720072006100740069006f006e0061006c0020004e0075006d006200650072007300200069006e00200076006f006e0020004b00750074007300630068006500720061002700730020005200650063006f006e0073007400720075006300740069006f006e0020006f0066002000460072006500670065002e007a00690070> \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The companion ZIP is supplied separately and embedded here.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\newcommand{\Q}{\mathbb Q}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\begin{document}
\begin{abstract}
Frege proposed to define real numbers as ratios of magnitudes but left the definition unfinished. In his reconstruction, Franz von Kutschera identifies each real number $r$ with a relation between a unit $Q$ and a magnitude $P$. The pair $(Q,P)$ belongs to this relation if $P$ measures $r$ units of $Q$ in at least one positive class, a collection of magnitudes that fixes their order. Von Kutschera claims that distinct numbers give disjoint relations. We disprove this claim. Two positive classes can order the same two magnitudes differently. In our counterexample, $P$ measures $\sqrt2-1$ units of $Q$ in one class and $\sqrt2$ units of the same $Q$ in another. We then prove that all irrational numbers, positive and negative, give exactly the same relation. Each rational retains its own. Only countably many relations remain, and neither addition nor strict order is well defined on them. If the ratio operator takes only $P$ and $Q$ as inputs, Boccuni and Panza's principle $\EP^*$ has no full model with an infinite first-order domain. In the preprint and accepted manuscript, the right side of $\EP^*$ can hold in one direction and fail in reverse even within one positive class. Correcting the subscript responsible for this failure leaves the two-class contradiction intact. Lean~4 verifies the collapse theorem, the Karrass--Solitar embedding, the infinite-domain result and the failure of symmetry.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}
\vspace*{-1.5\baselineskip}
\section{The collapse theorem}

On p.~110 of \emph{Freges Begr\"undung der Analysis}, Franz von Kutschera \cite{K} claims a bijection between binary codes for real numbers and certain relations on magnitudes. He then defines addition using the codes. The error is that the definition of the relation forgets which positive class supplied the measurement.

Fix a group $G$ admitting an injective homomorphism from $(\R,+)$. Write $A_t=A(t)$ and let $A$ range over \emph{all} such homomorphisms. With the unit first and the measured magnitude second, put
\begin{equation}\label{global}
 H_r=\{(A_t,A_{rt}): t>0,\ A\colon(\R,+)\hookrightarrow G\}\qquad(r\in\R).
\end{equation}
For Fregean magnitudes we take $G$ to be a permutation group with composition as its operation. Section~\ref{historical} verifies the connection with Definition~5.6 of \cite{K}.

\begin{theorem}\label{main}
For distinct real numbers $a,b$, the relations $H_a,H_b$ are equal if both numbers are irrational and disjoint otherwise. There are countably infinitely many distinct relations.
\end{theorem}
\begin{proof}
If $(Q,P)\in H_r$, then for every $n,m\in\Z$,
\begin{equation}\label{rational}
 P^n=Q^m\quad\Longleftrightarrow\quad nr=m.
\end{equation}
Indeed $A_{nrt}=A_{mt}$ exactly when $nrt=mt$. Thus a rational value, by taking $n\ne0$, excludes every other value at this pair.

Suppose $a,b$ are irrational. Each of the pairs $(1,b)$ and $(1,a)$ is linearly independent over $\Q$. There is a $\Q$-linear automorphism $L$ of $\R$ with $L(1)=1$ and $L(b)=a$. For any $(Q,P)=(A_t,A_{at})$ put
\[
 B_x=A_{tL(x)} .
\]
Then $B$ is injective and additive, has image $A(\R)$, and satisfies $B_1=Q$, $B_b=P$. This gives $H_a\subseteq H_b$. Interchanging $a,b$ gives equality. Since the image group is unchanged, a free action remains free. Every $H_r$ contains $(A_1,A_r)$ for any fixed $A$. Thus the distinct relations are indexed by $\Q$ together with one extra point.
\end{proof}

\newpage
\setlength{\parskip}{3pt plus 1pt}
\setlength{\abovedisplayskip}{7pt plus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt}
\section{What the proof changes}

\noindent\textbf{The automorphism.}
The proof needs a map fixing $1$ and sending $b$ to $a$. Take a $\Q$-linear functional $f\colon\R\to\Q$ vanishing at $1$ and nonzero at both $a$ and $b$. Such a functional exists by extending linear functionals from subspaces. First separate $a$ and $b$ individually from $\Q\cdot1$. If neither functional works for both points, the first vanishes at $b$ and the second at $a$, so their sum works for both. Set
\begin{equation}\label{shear}
 L(x)=x+\frac{f(x)}{f(b)}(a-b).
\end{equation}
Since $f(L(x))=f(x)f(a)/f(b)$, the formula with $a,b$ interchanged gives the inverse. This proof uses choice through linear extension. If $a\ne b$, $L$ cannot be increasing. It fixes the rationals pointwise, and an increasing map fixing this dense set fixes every real number. If the two positive classes coincided, $x>0$ would imply $L(x)>0$, forcing $L$ to be increasing by additivity. The classes therefore differ even though the image groups coincide.

\begin{proposition}\label{addition}
There is no binary operation $\oplus$ on these relations such that $H_x\oplus H_y=H_{x+y}$ for all $x,y>0$. Nor is there a relation $\prec$ on them with $H_x\prec H_y$ exactly when $x<y$ for all such inputs.
\end{proposition}
\begin{proof}
Write $c=\sqrt2$. Theorem~\ref{main} gives $H_{c-1}=H_c$. Adding the same $H_{2-c}$ would give
\[
 \boxed{\quad H_1=H_{c-1}\oplus H_{2-c}=H_c\oplus H_{2-c}=H_2.\quad}
\]
This contradicts \eqref{rational}. All three inputs are positive. For the order, $c-1<c$ would imply $H_c\prec H_c$, contradicting $c\not<c$.
\end{proof}

\section{Frege's conditions and von Kutschera's definition}\label{historical}

Frege describes real numbers as \emph{Relationen von Relationen} \cite[II, \S162]{F}. In \S173 he explains how a positive class determines an order. In \S245 he looks ahead to a definition by ratios and a proof that the real numbers themselves belong to the domain of a positive class.

For $A$ as in \eqref{global} with $G=\Sym(S)$, put
\[
 \Pos_A=\{A_t:t>0\},\qquad P<_A Q\quad\Longleftrightarrow\quad QP^{-1}\in\Pos_A
 \quad(P,Q\in A(\R)).
\]
\begin{lemma}\label{pos}
$\Pos_A$ is a positive class in Frege's sense. Its domain is $A(\R)$ and $A_x<_A A_y$ exactly when $x<y$.
\end{lemma}
\begin{proof}
The graphs of all these permutations and their inverses are single-valued, with domain and range $S$. The identity $A_0$ is excluded. Products of positives are positive, and both orders of taking a difference give elements of the domain, consisting of the positives, their inverses and the identity. This verifies \cite[II, \S175]{F} and \cite[5.1--5.3]{K}. Since $A_y A_x^{-1}=A_{y-x}$, the order agrees with the parameter order. For $x>0$, $A_{x/2}$ is a smaller positive.

For the boundary condition of \cite[II, \S\S193, 197]{F}, let $D$ be any predicate. Call $u>0$ a rim if $D(A_t)$ holds for $0<t<u$. Suppose a rim exists and $D(A_z)$ fails for some $z>0$. Every rim is at most $z$. Their supremum $b$ is positive and is a rim, since every $0<t<b$ lies below some rim. Each $v>b$ fails to be a rim, so some $0<t<v$ fails $D(A_t)$. Thus $A_b$ is the required boundary, even when $D$ has gaps.
\end{proof}

\newpage
\noindent\textbf{The missing class.}
In the argument following Definition~5.6, von Kutschera uses
\begin{equation}\label{VK}
 r\in s\ \land\ P^*(s)\ \land\ r\in s'\ \land\ P^*(s')
 \quad\Longrightarrow\quad s=s',
\end{equation}
where $P^*(s)$ means that $s$ is positive. We use his local representation on p.~109. Each positive class with a chosen unit gives a copy of the ordered additive reals. Let $A$ be its inverse coordinate map, with $A_1$ the unit and $A_0$ the identity. For $m\in\Z$ and an infinite set $M$ of positive digit positions put
\[
 f_n=\sum_{j\in M,\,j\le n}2^{-j},\qquad
 x=\sup_n f_n,\qquad r=m+x .
\]
For unit $Q=A_t$, $t>0$, the sums have coordinates $(m+f_n)t$, with supremum $(m+x)t$. Definition~5.6 quantifies existentially over classes, giving \eqref{global} on these systems. Conversely, Lemma~\ref{pos} admits every reparametrization in Theorem~\ref{main}. The irrational equalities hold on each underlying set and survive union over subsets of any fixed universe. The graphs in a common pair determine that set by projection, so \eqref{rational} still separates rational values. This addresses the size qualification in \cite[p.~111]{K}.

Every $r$ has such a code. Set $m=\lceil r\rceil-1$, $u=r-m\in(0,1]$ and $f_0=0$. Add $2^{-n}$ to $f_{n-1}$ exactly when the sum is strictly below $u$. Induction gives $0<u-f_n\le2^{-n}$, so ones occur arbitrarily late, including at every step if $u=1$. For $u=\sqrt2-1$, $f_0=f_1=0$ and $f_n>0$ for $n\ge2$. Omitting initial zeros changes no supremum. With this tail the integer parts $0$ and $1$ yield equal relations. The bijection on p.~110 and the addition and comparison rules on pp.~110--111 therefore fail.

On p.~111 von Kutschera identifies measurement with membership in the relation. Hence a magnitude with one irrational measure has every irrational measure relative to the same unit as the class varies. Nor can the countably many relations form the model claimed there. Under full semantics, completeness realizes uncountably many cuts of the rational multiples of the unit.

In his 1989 book von Kutschera presents D24 as the definition Frege intended \cite[p.~124]{KB}. Frege's published text stops before giving such a definition \cite[II, \S245]{F}, so the error belongs to the reconstruction. D24 again quantifies existentially over positive classes and identifies the real number with the resulting relation. Panza \cite[ch.~11, n.~16]{PB} questions the attribution of the binary representation to Frege. The collapse concerns the subsequent passage from codes to relations.

\section{An explicit counterexample without choosing a basis}\label{torus}

Put $\T=\R/\Z$. Identify a vector of $\T^2$ with translation by it. For any distinct positive irrationals $a,b$ let $d=b-a$ and define
\begin{equation}\label{family}
 A_t=(t/d,bt/d),\qquad B_t=(t/d,at/d)\pmod{\Z^2}.
\end{equation}
Both families add their parameters under composition. If $A_t$ is the identity, then $k=t/d$ and $bk$ are both integers. Irrationality of $b$ forces $k=0$, hence $t=0$. For $B$ use $ak$ instead. Each nonidentity translation has no fixed point.

Before reduction modulo $\Z^2$, the differences $A_t-B_t$ and $A_a-B_b$ are $(0,t)$ and $(-1,0)$. Thus
\begin{equation}\label{hits}
 Q=A_1=B_1,\qquad P=A_a=B_b,\qquad A_t=B_t\ \Longleftrightarrow\ t\in\Z .
\end{equation}
With $a=\sqrt2-1$, $b=\sqrt2$, we get $P<_A Q$ but $Q<_B P$. Indeed $QP^{-1}=A_{2-\sqrt2}=B_{1-\sqrt2}$, so this element is positive in the first class and negative in the second. This refutes \eqref{VK} with two common positive members. These actions are continuous. Theorem~\ref{main} allows unrestricted homomorphisms.

\newpage
\section{When does a ratio act as a function?}

By \eqref{rational}, a pair realizing a rational ratio determines that ratio uniquely. Do the input and ratio determine the output? In $(\R,+)$, $nY=mX$ determines $Y$ for $n>0$. On the torus, $A_{1/2}$ and $B_{1/2}$ in \eqref{hits} are distinct square roots of $Q$.

\begin{theorem}\label{functions}
For $G=\Sym(\T^2)$ and $r>0$, $H_r$ is single-valued exactly when $r$ is an integer. Its converse is single-valued exactly when $1/r$ is an integer. Both conditions hold exactly when $r=1$.
\end{theorem}
\begin{proof}
The two outputs at $Q$ in \eqref{hits} are $A_r,B_r$. Equality forces $r\in\Z$. Conversely, for every positive integer $n$ and every $(X,Y)\in H_n$, $Y=X^n$. Interchanging input and output gives $H_{1/r}$ by setting $u=rt$. The only positive integer with integer reciprocal is $1$.
\end{proof}

Panza \cite[\S5]{P} discusses Dummett's proposal \cite[ch.~22]{D} to collect instances of a ratio. The failure of single-valuedness already occurs on a fixed set. For positive $r\ne1$, every relation containing $H_r$ already fails one of the two single-valuedness requirements of \S175. Keeping the class on both sides, as in $((\Pos_A,A_t),(\Pos_A,A_{rt}))$, restores both properties by the uniqueness argument in Section~\ref{repair}.

\section{Euclid's Principle on bare pairs}

For Boccuni and Panza we cite the pagination of their preprint \cite{BP} and the accepted manuscript of \cite{BPj}. They describe an operator taking pairs of relations (p.~17) and treat the ratio expressions as singular terms (p.~20). We take the displayed arguments of $\mathcal R[P,Q]$ to be exhaustive and write $F(P,Q)$, numerator first. For positive pairs in classes $\Pos_A,\Pos_B$, $\mathrm{EP}$ then requires, for all positive integers $n,m$,
\begin{equation}\label{ep}
 F(P,Q)=F(P',Q')\ \Longrightarrow\
 \big(P^n<_A Q^m\ \Longleftrightarrow\ (P')^n<_B (Q')^m\big).
\end{equation}
Positive numerators exclude the negative and zero alternatives. In their notation $(R,S)$, the prose on p.~18 requires a positive denominator $S$, whereas the expansion of $\forall_{\mathcal X}S$ tests $\mathcal X R$. Both entries of our pairs are positive, so either restriction admits them.

\begin{proposition}\label{impossible}
No such function exists if all these positive classes are admitted. The obstruction persists for $\mathrm{EP}^*$ under full interpretation and even when the two ordered systems must have the same underlying group and the same unit.
\end{proposition}
\begin{proof}
In \eqref{hits} use the order reversal, put $(P',Q')=(P,Q)$ and take $n=m=1$. The premise is reflexive and the conclusion false. For the same-group version start with any injective $A$ and use $B_x=A_{L(x)}$ from \eqref{shear}, taking $a=\sqrt2-1$, $b=\sqrt2$. The unit and group coincide and the orders again reverse.

In $\EP^*$ their $(R,S),(R',S')$ stand for our $(P,Q),(P',Q')$. Formula (5.1) on p.~20 is intended to match multiples by the sizes of their initial segments. Starting at $P=A_x$, $x>0$, take the predicate
\[
 D_P(V)\quad\Longleftrightarrow\quad \exists y\ge x\ (V=A_y).
\]
It contains $P$ and is hereditary under $V\mapsto PV$ and $V\mapsto V^2$, since $x+y,2y\ge x$ for $y\ge x$. The first step generates the multiples described in the prose. In the hereditary clause \cite[p.~19]{BP}, the locally bound $R'$ in the subscript makes the current iterate the base, giving the second step. Neither reading reaches below $P$, so the inclusive segment through $P$ is $\{P\}$. The same holds at every base. Match $\{P\}$ and $\{Q\}$ each with itself by identity. In (5.1) the forward clause tests the locally bound multiple $S'$ from $R$ where the reverse uses $R'$. Here $R=R'$, so either choice gives the false test $P<_A Q\iff P<_B Q$.
\end{proof}

\newpage
\section{Scope and repair}\label{repair}

\noindent\textbf{Full semantics.}
The authors take the full model as the intended one for their base system, without insisting on it (p.~16, n.~28). Their systems $\mathrm{FMR}$ and $\mathrm{FMR}'$ both include $\EP^*$. On p.~21 they infer that each ratio on one domain is identical to a ratio on every other domain. This conclusion alone does not settle whether the operator takes the class as an argument. Under full semantics we have all binary relations on the first-order domain, all predicates on these relations and all binary relations between them.

\begin{corollary}\label{infinite}
If the ratio operator depends only on the two permutations, $\EP^*$ has no full model with an infinite first-order domain.
\end{corollary}
\begin{proof}
We prove the Karrass--Solitar embedding \cite[pp.~27--29]{BP} directly. Choose a Hamel basis $H$ of $\R$ over $\Q$. Define $J\colon\R\to\Q^{\Q}$ by extending $J(h)(q)=\mathbf{1}_{q<h}$ linearly from $h\in H$. For $t\ne0$, choose a rational $q$ below the largest member of its finite support and above all the others. Then $J(t)(q)$ is the coefficient of that largest member, so $J$ is injective.

Embed $\Q^2$ in the infinite domain $U$. The permutations $A_t(q,r)=(q,r+J(t)(q))$, extended by the identity elsewhere, give a faithful additive action. Put $B=A\circ L$ as in Proposition~\ref{impossible}. By Lemma~\ref{pos} both classes are positive. Full semantics admits both, so Proposition~\ref{impossible} rules out the operator. We use choice for $H$, the countable subset of $U$ and $L$.
\end{proof}

On this reading neither system has a full infinite model. This conclusion leaves open the question of models with restricted higher-order ranges.

\smallskip\noindent\textbf{A separate failure within one class.}
Fix a faithful additive action $A$ and write $x$ for $A_x$. For $r>0$ let $D_r(t)$ consist of the iterates from $r$ at most $t$, including $r$ if $r\le t$. The fixed-base step gives $r,2r,3r,\ldots$ and squaring gives $r,2r,4r,\ldots$. These are the exact iterates under full semantics, since the set of terms contains $r$ and is closed under the step, and induction puts every term in any such set.

For endpoints $t,u$ reachable from $r,s$ respectively, (5.1) as displayed asks for a relation $L$ satisfying
\[
\begin{aligned}
 &\forall x\in D_r(t)\quad \exists! y\in D_r(u)\quad L(x,y),\\
 &\forall y\in D_s(u)\quad \exists! x\in D_r(t)\quad L(x,y).
\end{aligned}
\]
The forward target uses $r$ where the reverse clause uses $s$. Here $r,s$ stand for the two bases $R,R^\prime$ in (5.1). Write $C$ for the right side of $\EP^*$ in this class. On positive pairs it requires $t<v\iff u<w$ for every numerator match $(t,u)$ and denominator match $(v,w)$.

\begin{proposition}\label{asym}
With the unprimed forward base of (5.1), either iteration gives
\[
 C\big((2,2),(1,2)\big)
 \qquad\text{\normalfont and}\qquad
 \neg C\big((1,2),(2,2)\big).
\]
\end{proposition}
\begin{proof}
Put $E(t)=D_2(t)$. For a numerator match from $2$ to $1$, every element of $E(t)$ has a unique partner in $E(u)$. Since $E(u)\subseteq D_1(u)$, every element of $E(u)$ has a unique preimage in $E(t)$. Thus the restriction of $L$ gives a bijection between finite nested sets, so $E(t)=E(u)$. A denominator match from $2$ to $2$ gives $E(v)=E(w)$, hence $v=w$ by taking maxima. Now $t<v$ means $v\notin E(t)$, equivalently $v\notin E(u)$, or $u<w$.

In reverse, match $1$ to $2$ at their first endpoints by $L=\{(1,2)\}$. This works because $2\in D_1(2)$ and $D_2(2)=\{2\}$. Match both denominators at $2$ by identity. The test now requires $1<2\iff 2<2$, which is false.
\end{proof}

\newpage
\noindent\textbf{Which comparisons recover the ratio?}
The asymmetry in Proposition~\ref{asym} prevents $C$ from defining equality even within one class. Replacing the forward target $D_r(u)$ by $D_s(u)$ makes the two clauses express a bijection of the intended segments, in line with the authors' explanation (pp.~19--20, 38). Neither this correction nor the choice of iteration affects Corollary~\ref{infinite}, whose proof uses identical bases and singleton segments.

With the corrected target and squaring, equal segment sizes match equal exponents. For a positive pair $(x,y)$ the tests are therefore
\[
  2^i x<2^j y \quad\Longleftrightarrow\quad x/y<2^{j-i}
  \qquad (i,j\ge0).
\]
Thus two positive ratios are indistinguishable exactly when they lie in the same interval $[2^k,2^{k+1})$, $k\in\Z$. For example, the tests do not distinguish $5/4$ from $3/2$.

\smallskip\noindent\textbf{Retaining the positive class.}
With the corrected target and fixed-base iteration, equal segment sizes instead match equal positive integer multiples. For $P=A_x$, $Q=A_y$ with $x,y>0$, put
\[
 \rho(\Pos_A,P,Q)=x/y.
 \qquad\text{Then}\qquad
 P^n<_A Q^m\quad\Longleftrightarrow\quad n(x/y)<m .
\]
A rational $m/n$ separates unequal ratios, so these comparisons determine the value independently of the parametrization. Each unit has a unique output in its class at each positive ratio. The reciprocal gives the inverse. Panza's later $\mathrm{EUCL}$ \cite[\S5.1]{P} explicitly includes the class in the ratio term.

In the fixed real-coordinate class on pp.~29--30, ordinary $\mathrm{EP}$ gives continuum many equivalence classes of pairs. Indeed $(x,1)$ realizes every positive ratio and the entire set of pairs has cardinality continuum. The same count follows for $\EP^*$ with fixed-base iteration and the primed target base. Naming each equivalence class by a distinct first-order object requires at least continuum many objects. Corollary~\ref{infinite} applies even when that many objects are available. Urbaniak's account \cite[\S\S5--6]{U} of Simons \cite[p.~40]{S} concerns one domain.

\smallskip\noindent\textbf{Formal verification.}
\leanarchive{} Lean~4.28.0 and Mathlib check 131 theorems in \texttt{Ratios.lean}. The proof of Corollary~\ref{infinite} includes the embedding, positivity and the contradiction for operators on relations or permutations. For relations it covers both expansions of the restriction on p.~18. Proposition~\ref{asym} is verified for both iterations. The local representation in \cite[p.~109]{K} and the authors' deductive systems are not formalized.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\setlength{\parskip}{0pt}

\end{document}